\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=15.65cm,textheight=24.6cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Heat kernel densities and null sets in stratified Banach--Lie groups},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Mathematics},pdfkeywords={Stratified Banach--Lie groups, heat kernel measures, Aronszajn null sets, Gaussian bridges}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Heat kernel densities and null sets]{Heat kernel densities and null sets in stratified Banach--Lie groups}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}
\subjclass[2020]{Primary 22E66; Secondary 28C20, 60J65, 53C17}
\keywords{Stratified Banach--Lie groups, heat kernel measures, Aronszajn null sets, Gaussian bridges}
\newcommand{\R}{\mathbb R}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\E}{\mathbb E}
\begin{document}
\begin{abstract}
We prove that the Aronszajn null sets and the hypoelliptic heat kernel null sets coincide in every stratified Banach--Lie group with finite-dimensional commutator subgroup. For every centered nondegenerate horizontal Gaussian and every $t>0$, the associated horizontal heat kernel admits a strictly positive, jointly Fr\'echet-smooth density with respect to the corresponding Gauss--Haar measure, with two-sided bounds of Gaussian type in the graded radius and rapid decay in the finite-dimensional higher layers. In particular the heat kernel is left- and right-quasi-invariant under the associated Cameron--Martin subgroup.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
In infinite-dimensional homogeneous spaces, a horizontal Gaussian replaces translation-invariant volume. When the higher layers are finite-dimensional, its product with vertical Lebesgue measure supplies a Gauss--Haar reference. Equivalence with the horizontal heat law requires control beyond the Gaussian marginal, since higher-layer endpoints depend on iterated integrals of the driving Brownian path.

Eldredge, Gordina, Le Donne and Li \cite{EGLL} introduced and compared notions of null sets in this setting, notably the directional Aronszajn condition and Gauss--Haar measures when the commutator subgroup is finite-dimensional. Their Theorem 6.5 proves the equivalence of the latter two notions of negligibility, in the full setting of stratified Banach--Lie groups considered below. Their Theorem 7.3 establishes equivalence with heat kernel null sets for infinite-dimensional Heisenberg-like groups, using quasi-invariance and heat kernel regularity in step two. They asked in Conjecture 8.5 whether the equivalence persists for every stratified Banach--Lie group with finite-dimensional commutator subgroup. The preceding analyses of hypoelliptic Brownian motion in step-two groups include Baudoin--Gordina--Melcher \cite{BGM} and Driver--Eldredge--Melcher \cite{DG}; related work on heat kernels in nilpotent semi-infinite-dimensional groups uses noise also in higher layers \cite{Melcher}. The density and Malliavin regularity results of \cite{DG} concern the Heisenberg-like case. For purely horizontal noise in arbitrary finite step, we prove joint conditional density estimates giving null-set equivalence and Cameron--Martin quasi-invariance.

Let $G=W\oplus C$ be a stratified Banach--Lie group in exponential coordinates as in \cite[Section 2.2]{EGLL}. Thus $W=V_1$ is a separable real Banach space, $C=\bigoplus_{j=2}^s V_j$ is finite-dimensional, the continuous Lie bracket respects the positive grading and the closed Lie algebra generated by $W$ is the whole algebra. Group multiplication is the finite Baker--Campbell--Hausdorff polynomial. Its dilations multiply $V_j$ by $r^j$. We equip each higher layer with a fixed Euclidean norm, and $C$ with Lebesgue measure $dz$. Let $\gamma$ be any centered nondegenerate Gaussian probability on $W$, meaning that every nonzero continuous linear functional has strictly positive variance. Let $B$ be a continuous $W$-valued Brownian motion with $B_1\sim\gamma$. Write $\gamma_t$ for the law of $\sqrt t B_1$ and $\nu_t$ for the law at time $t$ of the solution starting at the identity of the horizontal Stratonovich equation
\begin{equation}\label{SDE}
 \circ dg_t=dL_{g_t}\circ dB_t .
\end{equation}
The covariance-projection approximations in Section~\ref{sec:brownian} determine the limiting It\^o correction intrinsically from the Gaussian covariance.

Let
\[
 d=\dim C,\qquad Q_C=\sum_{j=2}^s j\dim V_j,\qquad
 \rho(z)=\max_{2\le j\le s}\norm{z_j}^{1/j}.
\]
When $C=0$ take $\rho=0$ and use unit mass as the measure on the zero-dimensional space.

\begin{theorem}\label{density}
For every such group and every nondegenerate centered horizontal Gaussian $\gamma$, and for every $t>0$, one has
\[
 d\nu_t(w,z)=p_t(w,z)\,d\gamma_t(w)\,dz ,
\]
where a version of $p_t$ on $W\times C$ is jointly Fr\'echet smooth and everywhere strictly positive. Each mixed derivative in $w,z$ is rapidly decreasing in $z$ uniformly on bounded subsets of $W$; the corresponding seminorms grow at most polynomially in $1+\norm{w}$ at fixed $t$. There exist $a,A,b>0$, depending on the group, chosen norms, Gaussian and Lebesgue normalization, such that
\begin{equation}\label{bounds}
 \begin{split}
 a t^{-Q_C/2}\exp[-A(\norm w+\rho(z))^2/t]
 &\le p_t(w,z)\\
 &\le A t^{-Q_C/2}\exp[-a(\rho(z)-b\norm w)_+^2/t].
 \end{split}
\end{equation}
\end{theorem}

\begin{theorem}\label{null}
In every stratified Banach--Lie group with finite-dimensional commutator subgroup, a Borel set is Aronszajn null if and only if it is heat kernel null, in the sense of \cite[Definitions 2.5 and 7.1]{EGLL}. For each $\gamma$, writing $H$ for its Cameron--Martin space, the corresponding heat kernel measure is quasi-invariant under left and right translation by the subgroup $H\oplus C$.
\end{theorem}

The constants in \eqref{bounds} depend on the fixed group, norms, Gaussian and Lebesgue normalization. When $C=0$, Theorem~\ref{density} holds with $p_t\equiv1$ and Theorem~\ref{null} is the Gaussian case of \cite[Theorem~6.5]{EGLL}. We henceforth assume $d=\dim C>0$.

The proof disintegrates the horizontal heat kernel along its horizontal endpoint. Section~\ref{sec:polynomial} establishes polynomial positivity, small-set control and oscillatory decay; Section~\ref{sec:brownian} constructs the stochastic equation and bounds its graded radius. Section~\ref{sec:translation} extracts Gaussian loop coordinates independent of the entire residual group path, and Section~\ref{sec:loops} realizes the required polynomial maps using iterated commutators. Section~\ref{sec:convolution} obtains the uniform density bound by convolution and completes the two-sided estimates; Section~\ref{sec:null} proves the equivalence of null sets.

\section{Two finite-dimensional polynomial estimates}\label{sec:polynomial}
Two finite-dimensional estimates will be applied to the independent Gaussian loop coordinates. Lemma~\ref{polypos} provides lower bounds and small-set control; Lemma~\ref{osc} and Proposition~\ref{smooth} yield smoothness through oscillatory decay.

\begin{lemma}\label{polypos}
Let $\zeta$ be standard Gaussian on $\R^n$, and let $P:\R^n\to\R^d$ be a polynomial map whose $i$-th row has degree at most $j_i\ge1$. Denote the homogeneous part of degree $j_i$ by $P_i^*$, write $Q=\sum_i j_i$, $D=Q-d$ and $\rho_*(y)=\max_i|y_i|^{1/j_i}$. Suppose there is $a_0$ with $P^*(a_0)=0$ and $\operatorname{rank}DP^*(a_0)=d$. If every coefficient of degree $k<j_i$ in the $i$-th row is bounded by $CM^{j_i-k}$, for some $M\ge1$, then
\[
 \mathbb P(P(\zeta)\in E)\ge c\int_E e^{-C'(M+\rho_*(y))^2}\,dy
\]
for all Borel $E\subset\R^d$. If $D>0$, then also
\begin{equation}\label{small}
 \mathbb P(P(\zeta)\in E)\le C'' |E|^{1/(D+1)},
\end{equation}
with the latter constant independent of all lower-order coefficients. If $D=0$ the law has a uniformly bounded density.
\end{lemma}
\begin{proof}
For $R\ge M$ scale the input by $R$ and the $i$-th output by $R^{-j_i}$. The resulting map differs in $C^1$ from $P^*$ on every fixed bounded neighborhood of $a_0$ by at most $C_1M/R$: each lower-order monomial costs a factor $(M/R)^{j_i-k}$. Select $d$ input coordinates $u$ with invertible derivative submatrix $L$ at $a_0=(u_0,v_0)$, and regard the other coordinates $v$ as parameters. Fix small balls about $u_0,v_0$. The derivative in the selected coordinates is uniformly close to $L$ on these balls, so that $\|I-L^{-1}D_{\rm sel}P^*\|\le1/4$. The normalized map for $R\ge C_2M$ satisfies the same bound with $1/2$ on the right. Reducing the parameter ball and increasing $C_2$ makes $P_R(u_0,v)$ arbitrarily small uniformly in $v$. If the selected ball has radius $r_0$, choose the target ball and this error so that $\|L^{-1}(y-P_R(u_0,v))\|\le r_0/2$. The map $u\mapsto u+L^{-1}(y-P_R(u,v))$ then maps the closed ball into itself and is a $1/2$-contraction. The fixed-point theorem yields a unique inverse there for each target, smooth by the inverse function theorem, with uniformly bounded forward Jacobian.

The density of $\zeta/R$ is at least $cR^ne^{-C_3R^2}$ on the fixed input neighborhood. Change variables in the selected directions, integrate the other directions and restore the output scaling. This gives measure domination by $cR^{n-Q}e^{-C_3R^2}\,dy$ on $\rho_*(y)\le c_0R$, where $c_0$ is chosen to fit the target ball. Decompose the target into $A_0=\{\rho_*\le c_0C_2M\}$ and $A_l=\{c_0 2^{l-1}C_2M<\rho_*\le c_0 2^lC_2M\}$ for $l\ge1$, using $R=2^lC_2M$ on $A_l$. On each part $R\le C_4(M+\rho_*(y))$; also $R\ge1$ so the polynomial prefactor is bounded below by an exponential with a changed constant. Adding the measure dominations proves the lower bound.

For the upper bound choose a $d$-column Jacobian minor $J$ whose degree-$D$ homogeneous term is nonzero. Such a minor is obtained from the rank condition, since the determinant's leading coefficient is precisely the corresponding minor of $DP^*$. Choose a unit vector where this nonzero homogeneous polynomial does not vanish; along lines parallel to that direction the highest univariate coefficient is fixed nonzero independently of the other coordinates and the lower terms of $P$. By complex factorization of this degree-$D$ univariate polynomial, the set where its modulus is at most $\epsilon$ lies in at most $D$ real intervals of lengths $O(\epsilon^{1/D})$: one of the $D$ distances to its complex roots must be at most $(\epsilon/|c|)^{1/D}$, with $c$ its leading coefficient. Conditional Gaussian density on a line is uniformly bounded, so
$\mathbb P(|J(\zeta)|\le\epsilon)\le C\epsilon^{1/D}$.

On the remaining event fix the unselected coordinates and consider the polynomial map of the selected coordinates. Any noncritical target has at most $\prod_i(j_i+1)$ noncritical preimages; this bound in fact holds for the noncritical preimages of every target. To verify it, take any finite set of such preimages of a target $y$. Adding $\delta u_i^{j_i+1}$ to the $i$-th row of its equation preserves a distinct nearby solution for each preimage by the implicit function theorem if $\delta\ne0$ is sufficiently small. With the unselected coordinates fixed, form $\R[u_1,\ldots,u_d]/I_\delta$, where $I_\delta$ is generated by $P_i(u)-y_i+\delta u_i^{j_i+1}$ for $1\le i\le d$ (the fixed parameters are suppressed). Since $\deg P_i\le j_i$ and $\delta\ne0$, each monomial divisible by $u_i^{j_i+1}$ reduces modulo $I_\delta$ to a linear combination of monomials of strictly lower total degree. Induction on total degree therefore gives a spanning set of at most $\prod_i(j_i+1)$ monomials, with each exponent bounded by $j_i$. Evaluation at distinct solutions gives linearly independent functionals on this quotient: products of linear separating factors normalized to be one at a selected solution and zero at each other solution are Lagrange interpolation polynomials. Hence every finite set of noncritical preimages has the indicated cardinality bound. Partition the open noncritical domain into countably many Borel pieces on which a local inverse applies (using a countable base of inverse-function neighborhoods). The change of variables inequality on $|J|>\epsilon$, together with the Gaussian density upper bound, then gives $C|E|/\epsilon$ after integration over the remaining coordinates. Balance this bound and $C\epsilon^{1/D}$ by taking $\epsilon=|E|^{D/(D+1)}$ for finite positive $|E|$; the null-set case follows by letting $\epsilon\downarrow0$, and infinite measure needs no bound. This proves \eqref{small}. When $D=0$ all rows are affine and their linear part has rank $d$, so the fixed positive definite Gaussian covariance gives the uniform density bound.
\end{proof}

\begin{corollary}\label{cor:integrability}
The estimate \eqref{small} persists under independent mixing over lower-order coefficients with fixed highest parts. If $D>0$, the mixture has an $L^r$ density bounded uniformly in the mixing law for $1<r<1+1/D$.
\end{corollary}
\begin{proof}
The bound is preserved upon averaging the conditional probabilities and implies absolute continuity. For a probability density $q$ satisfying the estimate, taking $E=\{q>t\}$ gives $|E|\le Ct^{-(D+1)/D}$; also $|E|\le 1/t$. In the layer-cake formula $\int q^r=r\int_0^\infty t^{r-1}|\{q>t\}|\,dt$, use the latter bound below one and the former above one. This proves the uniform $L^r$ bound.
\end{proof}

\begin{lemma}\label{osc}
Let $u=(u_{lr})_{1\le l\le N,\,1\le r\le j}$ consist of independent centered Gaussian variables of common variance one or two, where $j\ge2$. For deterministic coefficients $a_l$ bounded away from zero and a real polynomial $B(u)$ of total degree less than $j$, one has
\begin{equation}\label{oscineq}
 \left|\E e^{i(\lambda\sum_{l=1}^N a_l\prod_{r=1}^j u_{lr}+B(u))}\right|
 \le C(1+|\lambda|)^{-N/2^{j-1}}.
\end{equation}
The constant is independent of the lower-degree polynomial, including arbitrary linear modulation.
\end{lemma}
\begin{proof}
For any bounded function $f$ of independent sets of variables, Cauchy--Schwarz over the variables complementary to one column bounds $|\E f|^2$ by $\E_{\rm rest}|\E_{\rm col}f|^2$. Expanding the squared modulus introduces an independent copy of that column and differences the phase when $f=e^{iP}$. Apply this operation successively to columns $1$ through $j-2$, each time treating the already doubled columns and all remaining columns as complementary variables. After $j-2$ applications, $|\E e^{iP}|^{2^{j-2}}$ is bounded by the absolute expectation with the mixed-difference phase. The mixed difference of the leading phase is
\[
 \sum_l b_l u_{l,j-1}u_{lj},
 \qquad b_l=\lambda a_l\prod_{r\le j-2}(u_{lr}-u'_{lr}).
\]
Every monomial of $B$ surviving the differences had to include at least one variable from every differenced column; since its total degree is less than $j$, it is at most linear in the last two columns. Conditional on the earlier columns and copies, it thus contributes a constant and linear coefficients in the independent Gaussian pairs. For a pair of independent centered Gaussians $X,Y$ of variance $v\in\{1,2\}$,
\[
 |\E e^{i(bXY+\alpha X+\beta Y)}|
 \le \E e^{-v(bX+\beta)^2/2}
 \le \min(1,C|b|^{-1}).
\]
The first estimate uses the Gaussian characteristic function of $Y$ given $X$. The second follows from the Gaussian density upper bound and substitution $x\mapsto bx+\beta$, or trivially from the bounded integrand. In particular this is at most $C\min(1,|b|^{-1/2})$. The surviving linear phase separates across the rows, so multiply these estimates and take the expectation over the differenced columns. Each $u_{lr}-u'_{lr}$ is a centered nondegenerate Gaussian with finite absolute negative half moment, since its density is bounded near zero and integrates to one. The pairs of copies are independent across all rows and columns. For $|\lambda|\ge1$ the resulting bound is $C|\lambda|^{-N/2}$. Taking the $2^{j-2}$-th root yields \eqref{oscineq}. When $j=2$ there are no differenced columns and the paired Gaussian estimate already gives this conclusion. For $|\lambda|<1$ enlarge the constant to use the trivial bound.
\end{proof}

We next obtain a joint Fr\'echet-smoothness criterion allowing the Gaussian decomposition to depend on the dominant frequency layer and direction. Let $W$ be a real Banach parameter space and $Y(w)=(Y_{hi}(w))_{2\le h\le s,\,1\le i\le d_h}$ a family of finite-dimensional random laws. Assume that for every specified $j,i$ and every positive integer $N$ the same family of laws has a representation with independent standard Gaussian variables $u_{lr}$, $1\le l\le N$, $1\le r\le j$, independent of all remaining data, such that:
\begin{itemize}
 \item the $h$-layer consists of polynomials in $u$ of degrees at most $h$; the degree-$j$ parts in layer $j$ vanish except in row $i$, where the part is $\sum_l a_l\prod_{r=1}^j u_{lr}$ with deterministic nonzero $a_l$;
 \item all coefficients are continuous polynomials in $w$ with random multilinear coefficients whose operator norms have every finite moment. The bounds may depend on the chosen representation.
\end{itemize}

\begin{proposition}\label{smooth}
Under these assumptions, $Y(w)$ has a jointly Fr\'echet-smooth density $q(w,y)$. All mixed derivatives are rapidly decreasing in $y$ uniformly for $w$ in bounded sets; each such seminorm grows at most polynomially in $1+\norm w$.
\end{proposition}
\begin{proof}
Denote the characteristic function by $\Phi(w,\xi)$. For each fixed representation, the coefficient assumptions allow arbitrary derivatives of $\Phi$ in the Banach parameter $w$ and finite-dimensional frequency $\xi$ under the expectation. Indeed the polynomial derivative formulas and Taylor remainders on bounded balls have bounds by integrable random polynomials in the Gaussian coordinates, in the coefficient norms, and in $1+|\xi|$; the bounds are uniform for the Banach derivative directions in the unit ball. Dominated convergence therefore gives continuity in the operator norm and Fr\'echet differentiability at each order. The functions obtained from any of the representations agree, including their actual derivatives, since the laws agree for all $w$.

Put $L=|\xi|\ge2$ and define $b_2=1/2$ and $b_{h+1}=b_h/(2^h(h+1))$ for $2\le h<s$. For $L$ sufficiently large there is at least one component with $|\xi_{hi}|\ge L^{b_h}$, since some component is at least $L/\sqrt d$ where $d=\sum_h d_h$. Choose the largest such layer $j$ and one qualifying index $i$. Use the representation for this $j,i,N$. Every layer higher than $j$ has all its frequencies at most $L^{b_{j+1}}$ (when $j=s$ the higher layers are absent). The phase from the layers up to $j$ has leading degree exactly $j$ in the indicated row-product form with scalar $\lambda=\xi_{ji}$, plus a polynomial of degree less than $j$. Put the exponential of the higher-layer phase in the amplitude.

More explicitly, differentiate $k$ times in $w$ and any prescribed number of times in $\xi$. Each differentiated expectation is a finite sum of oscillatory integrals with polynomial amplitudes, whose coefficient moment bounds grow at most as $C(1+L)^k(1+\norm w)^C$. View the standard Gaussian density in $n=Nj$ coordinates as the variance-two Gaussian density times $2^{n/2}e^{-|u|^2/4}$, putting the last factor into the amplitude $A(u)$, together with the polynomial and the higher-phase exponential. With the remaining data fixed, $A$ is Schwartz. Fourier inversion in $u$ expresses the integral against the variance-two Gaussian as a mixture of lower-phase integrals with extra linear modulations. Apply Lemma~\ref{osc} uniformly in these modulations:
\[
 |\text{integral}|\le C L^{-b_jN/2^{j-1}}\norm{\widehat A}_{L^1}.
\]
For a Schwartz amplitude in $\R^n$, its Fourier $L^1$ norm is at most $C_n\sum_{|\beta|\le n+1}\norm{\partial^\beta A}_1$: for $|\eta|\le1$ use the amplitude norm, while for $|\eta|>1$ choose a largest coordinate of $\eta$, integrate by parts $n+1$ times in that coordinate, and integrate the resulting $O(|\eta|^{-n-1})$ bound. Each differentiation hitting a higher-phase exponential costs at most a factor $CL^{b_{j+1}}$ times a polynomial with controlled coefficient moments. The others hit polynomials or the Gaussian, all integrable after multiplication by $e^{-|u|^2/4}$. Taking the expectation over the remaining random data (using H\"older for products of coefficient norms) gives the total bound
\[
 C(1+\norm w)^C L^{k-b_jN/2^{j-1}+(Nj+1)b_{j+1}}
 \le C(1+\norm w)^C L^{k-b_jN/2^j}.
\]
The last inequality uses $(Nj+1)/(j+1)\le N$ for $N\ge1$; for $j=s$ there is no higher-phase loss. The derivative directions may range over the unit ball, without changing the bound. For any prescribed decay order, fix $N$ sufficiently large simultaneously for the finitely many candidate pairs $(j,i)$; the constants may depend on this choice. The same derivatives for bounded frequency are bounded polynomially in $1+\norm w$ by the moment assumptions. Consequently $\Phi$ and each mixed parameter-frequency derivative have arbitrary inverse-power decay.

The inverse Fourier integral is absolutely convergent uniformly on bounded sets of $w$. Its derivatives in $y$ insert powers of $\xi$ and its derivatives in $w$ obey the bounds just established. Standard differentiation under the integral in Banach operator norm, justified by these dominating bounds, gives joint smoothness; integration by parts in $\xi$ gives arbitrary powers of decay in $y$. Fourier uniqueness identifies this inverse transform with the density of the probability law. In particular its real continuous version is nonnegative everywhere, since a negative value would give negative measure on a neighborhood. This proves all assertions.
\end{proof}

\section{Horizontal Brownian motion and finite-dimensional approximations}\label{sec:brownian}
We construct the horizontal Brownian motion by finite-dimensional projections, solve the triangular Stratonovich system and prove a sub-Gaussian bound for the graded path radius. Write $J:W^*\to W$ for the covariance map
$\ell(Jk)=\E[\ell(B_1)k(B_1)]$ and $H$ for the associated Cameron--Martin space. Choose a countable norm-determining sequence of continuous functionals (possible by separability and Hahn--Banach), and orthonormalize it in the positive definite covariance form, omitting dependent elements. Denote the resulting sequence by $\ell_i$ and put $h_i=J\ell_i$, so $\ell_i(h_j)=\delta_{ij}$ and the $h_i$ are orthonormal in $H$. The original functionals lie in the algebraic span of this sequence and generate the Borel sigma field of $W$. The span of $h_i$ is dense in $W$: if a functional $\ell$ annihilates all $h_i$, then its Gaussian variable $\ell(B_1)$ is independent of every finite family of the orthonormal coordinates, hence of the sigma field they generate. It is independent of itself and therefore deterministic; its variance is zero; nondegeneracy gives $\ell=0$.

Let $P_n x=\sum_{i\le n}\ell_i(x)h_i$ and $B_t^n=P_nB_t$, using $P_n=I$ once $n\ge\dim W$ in the finite-dimensional case. The coordinates $\ell_i(B_t)$ are independent standard real Brownian motions. For each $t$, $P_nB_t$ equals the Bochner conditional expectation given the first $n$ coordinates of $B_t$. This follows by evaluating every functional: the residual is centered jointly Gaussian, uncorrelated with these coordinates. Since these functionals determine the Borel sigma field, the conditional expectations converge in all $L^p(\Omega;W)$ for finite $p>1$. Indeed, approximate $B_t$ in Bochner $L^p$ by finite simple random vectors, apply scalar martingale convergence to their indicator coefficients and use conditional expectation contractivity, since the coordinate sigma fields increase to the sigma field generated by $B_t$. Gaussian moments are finite by Fernique's theorem. The processes $B_t-B_t^n$ are continuous Banach-valued martingales, whose norm is a nonnegative submartingale by conditional Jensen. Doob's inequality therefore gives
\begin{equation}\label{Brownianlimit}
 \E\sup_{0\le t\le1}\norm{B_t^n-B_t}^p\longrightarrow0
 \quad(1<p<\infty).
\end{equation}

For $x$ in exponential coordinates put $\mathcal L(x)v=dL_x(e)v$ for horizontal $v\in W$. Differentiating the finite BCH polynomial in its second argument at zero gives $\mathcal L_1(x)v=v$, and each $\mathcal L_j(x)v$ for $j\ge2$ is a weighted polynomial of degree $j-1$ in the lower-layer variables and linear in $v$. Each bracket in these polynomials is continuous in the fixed Banach and finite-dimensional norms. Thus the corresponding bounds for every finite polynomial are uniform when restricted to the finite-dimensional approximating subalgebras, by evaluating the same continuous multilinear maps on the entire graded algebra.

The solution $g^n$ of the finite-dimensional horizontal equation has It\^o form
\begin{equation}\label{Ito}
 dg_t^n=\mathcal L(g_t^n)dB_t^n+b_n(g_t^n)dt,\qquad
 b_n(x)=\frac12\E_\xi[D\mathcal L(x)[\mathcal L(x)P_n\xi]P_n\xi],
\end{equation}
where the independent Gaussian $\xi$ has law $\gamma$. Indeed the covariance contraction of the two horizontal arguments in the derivative gives the finite-dimensional Stratonovich correction. The $j$-th correction is a polynomial of weight $j-2$ in the lower layers, and the first correction vanishes. Starting from the first layer one can solve uniquely by integration, successively in the higher finite-dimensional layers, with no explosion. 

Define the corresponding limiting equation by \eqref{Ito} with $P_n$ replaced by the identity and $dB^n$ by $dB$. For a predictable operator-valued integrand $U:W\to V_j$, where the target is Euclidean, the integral is defined from elementary predictable processes by the isometry with squared norm $\E\int_0^1\E_\xi\norm{U_t\xi}^2\,dt$. Its coordinate quadratic variations sum to the integral of $\E_\xi\norm{U_t\xi}^2$; this follows first for elementary processes from the independent Gaussian increments and then by the same isometry. In the polynomial equations the integrands can be approximated by adapted time-step evaluations (with truncations when necessary), using their continuity and moment bounds. Because each target layer $V_j$ for $j\ge2$ is finite-dimensional, the limiting higher-layer system uses Euclidean It\^o integration.

We establish uniform supremum-moment bounds and $L^p$ convergence by induction through the layers. By induction through the layers all finite moments of the supremum of each lower-layer coordinate are finite, uniformly for $g^n$ and the limiting process. The first layer has this property by \eqref{Brownianlimit} and the Gaussian path moments. For the next layer, the polynomial integrand bound, the uniform moments of $P_n\xi$ from conditional expectation contractivity, and H\"older give all finite moments of its integrated quadratic variation and of the drift total variation. The finite-dimensional Burkholder--Davis--Gundy inequality and the drift estimate give the asserted supremum-moment bounds. Define the limiting process by the same induction. Now compare the $j$-th stochastic integrands in their quadratic variation norm, writing their difference applied to $\xi$ as
\[
 (\mathcal L_j(g^n)-\mathcal L_j(g))P_n\xi
             +\mathcal L_j(g)(P_n\xi-\xi).
\]
By the induction hypothesis the lower layers converge in every finite $L^p$ in the uniform path norm. Differences of polynomial expressions are bounded by their differences in arguments times a polynomial of their sizes, by multilinearity. H\"older's inequality, the uniform moment bounds, and the $L^p$ convergence of $P_n\xi$ therefore imply convergence of the displayed difference in the corresponding $L^p$ integrated quadratic variation norm. The drift difference is controlled by the same argument applied to the covariance contraction (a finite polynomial with two Gaussian factors). Burkholder--Davis--Gundy then gives $L^p$ convergence in the supremum of the $j$-th layer. This completes the induction and constructs the solution of \eqref{SDE} with the stated limiting correction, independently of the approximating family. The layerwise integral equations also give uniqueness in this interpretation.

For any continuous group path $g$ from the identity define the graded radius
\[
 R(g)=\sup_{0\le t\le1}\max_{1\le j\le s}\norm{g_{t,j}}^{1/j}.
\]
We claim that
\begin{equation}\label{radius}
 \mathbb P(R(g)>u)\le C e^{-cu^2}\quad(u\ge0).
\end{equation}
For the first layer, Fernique's theorem is applied to the continuous Gaussian random element $B$ in $C([0,1],W)$. Suppose the lower layers already satisfy the estimate. On $[0,1]$, for large $u$, stop the $j$-th layer at the first time any lower layer exceeds its respective threshold $u^h$. On the stopped interval the weight $j-1$ of the martingale integrand and the fixed covariance give a deterministic bound $Cu^{2j-2}$ for the quadratic variation of each coordinate; the drift variation is bounded by $Cu^{j-2}$ by its weight. For sufficiently large $u$, this drift is at most half the coordinate threshold $c_j u^j$, where $c_j>0$ is fixed by the layer dimension. The exponential martingale maximal inequality bounds the probability that a coordinate martingale with quadratic variation at most $Cu^{2j-2}$ reaches a fixed multiple of $u^j$ by $C'e^{-c'u^2}$: apply the supermartingale $\exp(\theta M_t-\theta^2\langle M\rangle_t/2)$ to each sign and optimize $\theta$. A finite union over coordinates and the lower-layer stopping event gives the same bound for the next layer. Induction proves \eqref{radius}; bounded $u$ are covered by increasing $C$.

\section{Translation of paths and exact Gaussian independence}\label{sec:translation}
Let $g$ be any continuous group path from the identity and $h$ a zero-starting piecewise linear path in $W$. In group notation define $T_hg=ug$, where $u_0=e$ and
\begin{equation}\label{Th}
 u^{-1}du=\operatorname{Ad}_{g_t}\,dh_t .
\end{equation}
The equation on the right is of finite variation and the left logarithmic derivative specifies an ordinary differential equation in the nilpotent group. Existence and uniqueness follow layer by layer from the BCH coordinate polynomials. The identity
\begin{equation}\label{action}
 T_h T_kg=T_{h+k}g
\end{equation}
holds for all such shifts. Indeed, if $v^{-1}dv=\operatorname{Ad}_g dk$ and $u^{-1}du=\operatorname{Ad}_{vg}dh$, the finite-variation product rule yields $(uv)^{-1}d(uv)=\operatorname{Ad}_{v^{-1}}u^{-1}du+v^{-1}dv=\operatorname{Ad}_g(dh+dk)$. This proves \eqref{action}. When $g$ solves the finite-dimensional Stratonovich equation driven by $B^n$, the product rule for $ug$ gives $(ug)^{-1}\circ d(ug)=dh+dB^n$. By uniqueness of the triangular Stratonovich system, $T_hg$ is the solution driven by $B^n+h$.

We give precise weighted bounds for the dependence on the background and the controls. Since the algebra is nilpotent of step $s$, its adjoint formula is the finite polynomial
$\operatorname{Ad}_{g_t}=\sum_{a=0}^{s-1}(\operatorname{ad}_{\log g_t})^a/a!$.
In each term of the BCH equations determining the $j$-th layer of $ug$ or $u^{-1}du$, all layer weights sum to $j$ and each occurrence of $dh$ has weight one. Successive integrations in the triangular ordinary differential equation preserve this count. Thus if $h=\sum_l z_l h^l$ is linear in finitely many scalar parameters, the $j$-th coordinate of $(T_hg)_t$ is a polynomial in those parameters of degree at most $j$. Its leading degree-$j$ part is obtained by suppressing all background $g$ coordinates, since any occurrence of a background layer costs at least one weight and reduces the count available to control occurrences. It is therefore the degree-$j$ endpoint of the deterministic controlled path obtained from the trivial background. Similarly, if $t w$ is included among the shift controls, it has weight one, and every coefficient of degree $k$ in the scalar parameters is a continuous polynomial in the Banach variable $w$, with weighted degree at most $j-k$.

To verify the quantitative versions, restrict first to $R(g)+\|h\|_{\rm var}\le1$. In each fixed iterated integral, all coordinates of $g$ are bounded by one, each continuous bracket has a bounded multilinear norm, and integrals with respect to $dh$ are bounded by its total variation. Induction by layers in the ordinary differential equation for $u$, followed by BCH multiplication with $g$, bounds every layer by a constant depending only on the fixed Lie algebra and $s$. General backgrounds and controls are reduced to the unit bound by the group dilation, which multiplies the control by its weight-one scaling and intertwines \eqref{Th}. This gives
\begin{equation}\label{pathbound}
 R(T_hg)\le C(R(g)+\|h\|_{\rm var}).
\end{equation}
The same multilinear integral expansion bounds each homogeneous degree-$k$ parameter coefficient in layer $j$ by a constant times $R(g)^{j-k}$ and the product of the $k$ prescribed control variations; if $tw$ is also present, use $R(g)+\norm w$ in the remaining weight and obtain corresponding bounds on each $w$-multilinear coefficient. Every bracket is a fixed continuous map on the ambient Banach--Lie algebra; the constants of these bounds depend only on the group, norms and chosen controls, uniformly over the finite-dimensional approximations. The finite integrals likewise show continuity in the uniform coordinate topology for $g$ and the variation norm for $h$ on bounded sets: differences of their products have at least one difference of inputs; integrate bounded other factors successively. These facts will be used in passing finite-dimensional translations to the Gaussian limit.

Select finitely many piecewise linear loops $h^l$ with values in the span of finitely many $h_i$, endpoints zero, and orthonormal derivatives in the Cameron--Martin path inner product
$\int_0^1\langle\dot h^l_t,\dot h^k_t\rangle_H\,dt$.
Their Gaussian coordinates are
\[
 Z_l=\sum_i\int_0^1\langle\dot h^l_t,h_i\rangle_H\,d\ell_i(B_t).
\]
All sums here are finite. They are independent standard Gaussians and independent of $B_1$, since their covariance with any horizontal endpoint coordinate is the inner product of the derivative with a constant path velocity, which is zero by the loop endpoint condition. Define the residual group path
\begin{equation}\label{residue}
 U=T_{-tB_1-\sum_l Z_l h^l}g .
\end{equation}
The path in the subscript is piecewise linear for each outcome. We prove that the entire residual path $U$ in \eqref{residue} is independent of $(B_1,Z)$.

First take $n$ large enough to contain the directions of all the loops. Use the corresponding $g^n,B^n$ and let $U^n=T_{-tB_1^n-\sum_l Z_l h^l}g^n$. Under a deterministic shift of the finite-dimensional Brownian path by $t v+\sum_l a_lh^l$, for $v\in P_nW$, the tuple $(B_1^n,Z)$ is shifted by $(v,a)$, whereas $U^n$ is unchanged by \eqref{action} and the Stratonovich translation identity. The law of the shifted path relative to the original Brownian law has the density
\[
 \exp\{\langle v,B_1^n\rangle_H+a\cdot Z
              -(\norm v_H^2+|a|^2)/2\}.
\]
For these piecewise linear shifts this follows by partition into the finitely many linearity intervals, applying the finite Gaussian increment likelihood ratio, and observing that the conditional Brownian bridges within the intervals are unchanged. The Cameron--Martin path norm splits as the sum of the two squared norms because the loops have zero endpoints and are orthonormal. View $g^n$ as a measurable functional of the driving path. Equivalence of shifted and unshifted laws, adapted step approximations to the It\^o integrals and the finite-variation shift rule identify the shifted functional almost surely with the translated solution by triangular uniqueness. Therefore the invariance of $U^n$ implies, for every bounded Borel function $F$ of that path,
\[
 \E\big[F(U^n)e^{\langle v,B_1^n\rangle_H+a\cdot Z}\big]
 =\E[F(U^n)]e^{(\norm v_H^2+|a|^2)/2}.
\]
All exponential moments on the left are finite by Gaussianity and boundedness of $F$. Uniqueness of finite-dimensional Gaussian Laplace transforms applied to the signed measure weighted by $F$ proves that $U^n$ is independent of $(B_1^n,Z)$.

Now pass to the limit $n\to\infty$. The convergence in all finite path $L^p$ proved above implies convergence in probability of the paths and the endpoints; the shift paths converge in variation because their difference is $t(B_1^n-B_1)$. The path continuity of \eqref{Th} gives $U^n\to U$ in probability. Independence passes under joint weak convergence, since products of bounded continuous test functions characterize product laws on these separable metric path spaces. Hence $B_1,Z,U$ are mutually independent. Furthermore \eqref{pathbound}, \eqref{radius}, and the finite Gaussian tails of $Z$ give a sub-Gaussian bound on $R(U)$; the variation of the shift is bounded by $\norm{B_1}+C|Z|$, and $\norm{B_1}\le R(g)$.

We have obtained the exact conditional representation
\begin{equation}\label{version}
 \mu_w=\operatorname{Law}\left[\big(T_{tw+\sum_l Z_lh^l}U\big)_{1,C}\right]
 \qquad(w\in W).
\end{equation}
Here the symbol $t$ inside the path $tw$ denotes its path parameter in $[0,1]$, and the subscript $1,C$ means its higher-layer endpoint. The background path has zero first-layer endpoint, and the loops end at zero, so the horizontal endpoint of the shifted path is $w$. Equation \eqref{action} gives the original path back on substituting $w=B_1$ in this representation. Independence shows it is a conditional law, pointwise defined for every $w$. Its dependence on $w$ is weakly continuous by continuity of the path transformation and bounded convergence for bounded continuous test functions. Different finite orthonormal families of loops give versions that agree for $\gamma$-almost every $w$; full support of $\gamma$ and weak continuity imply they agree for every $w$, by testing bounded continuous functions (which determine probability measures). This includes the empty loop family, so all such families give the same weakly continuous conditional laws for every $w$. Finally the bounds following \eqref{pathbound} give all finite moments of the multilinear coefficient norms for the polynomials in $w$ and $Z$ in this representation, because the background radius has the stated tail.

\section{Construction of loop coordinates and the density}\label{sec:loops}
We realize the orthonormal loops of Section~\ref{sec:translation} by iterated group commutators so that \eqref{version} meets the hypotheses of the polynomial estimates. For each layer $V_j$ choose a basis of iterated brackets of length $j$, with leaves in the span of finitely many $h_i$. Such brackets span the layer because the span of the $h_i$ is dense in $W$, the bracket is continuous, and the layer is finite-dimensional and generated by brackets of horizontal vectors. For each selected basis bracket $e_{ji}$, replace its $j$ horizontal leaves $v_r$ by straight paths with increments $u_rv_r$; replace each interior bracket of two words $A,B$ by the group word $ABA^{-1}B^{-1}$, and inverses by their reversed paths with reversed increments. Arrange all the resulting segments in successive, disjoint time intervals within $[0,1]$. The resulting driving path is a piecewise linear loop with scalar parameters $u_1,\dots,u_j$. Each leaf parameter appears with positive and negative orientations in the word, but different parameters have derivative supports in disjoint time intervals. Each individual leaf path has zero total increment: the top-level commutator word subtracts precisely the corresponding contributions from its inverse words. Thus the scalar coefficient paths are permissible loops and their Cameron--Martin path derivatives are orthogonal. Normalizing each separately gives orthonormality and changes the parameter scales by fixed nonzero constants.

For this controlled path the deterministic endpoint is the selected word. Its lower layers of weight less than $j$ are zero, and its logarithm in layer $j$ is
\begin{equation}\label{loopword}
 c\prod_{r=1}^j u_r\,e_{ji}\qquad(c\ne0).
\end{equation}
Indeed, if two words have first possible logarithmic weights $a,b$, the BCH formula shows that their group commutator has first possible weight $a+b$ equal to the bracket of their respective weight-$a$ and weight-$b$ coefficients. For example modulo weights above $a+b$, conjugating the second exponential by the first exponentiates the second logarithm plus their bracket; multiplying by its inverse leaves the bracket at that weight, as every extra bracket increases the weight. Induction up the binary word proves \eqref{loopword}. If a leaf parameter is zero, its leaf word becomes the identity. The successive commutators containing that identity become identities, up to the root. Consequently the entire controlled endpoint equals the identity whenever any of its leaf parameters is zero. We may concatenate arbitrarily many such words, keeping separate time intervals and hence orthogonal leaf paths. The degree-$h$ homogeneous part in layer $h$ of the endpoint in \eqref{version} is exactly the corresponding layer of the deterministic product of words, by the leading-degree property following \eqref{action}.

For positivity use exactly one copy of every chosen basis bracket. In each word distinguish one leaf variable, set it equal to zero, and set all other leaf variables to one. Let $a_0$ denote this common input to the control map. At this input every word is the identity, so every homogeneous output layer vanishes. In the derivative columns corresponding to the distinguished variables, each word contributes zero below its own starting layer and a nonzero multiple of its associated basis vector in that layer, by \eqref{loopword}. At $a_0$ the product derivatives add since the factors are identities. Arranging both rows and these columns in order of weights, the resulting square Jacobian is block triangular with invertible diagonal blocks. Therefore the hypothesis of Lemma~\ref{polypos} holds for the highest homogeneous parts of the conditional polynomial map for every value of the background $U$ and $w$. The $k$-th degree coefficient in layer $j$ is bounded by $C(1+\norm w+R(U))^{j-k}$. Apply that lemma conditionally on $U$; the independent Gaussian input remains standard, and its leading homogeneous map is fixed. Integrate the lower bound on an event $R(U)\le M_0$ of positive probability, which exists by the radius estimate. The upper small-set estimate can be integrated on the whole probability space, since its constant is independent of all lower coefficients. Since all commutator layers have weight $j\ge2$, $D=Q_C-d=\sum_{j=2}^s(j-1)\dim V_j\ge d>0$. Thus
\begin{equation}\label{conditionalbounds}
 \begin{split}
 \mu_w(E)&\ge c\int_E\exp[-C(1+\norm w+\rho(z))^2]\,dz,\\
 \mu_w(E)&\le C|E|^{1/(D+1)}
 \end{split}
\end{equation}
for every $w$ and every Borel set $E\subset C$. Switching between basis coordinate suprema and the chosen Euclidean norms of the layers changes only fixed constants in the graded radius. The first inequality implies the desired lower bound at time one up to adjusting constants, since $(1+x)^2\le2+2x^2$. The second proves absolute continuity for all $w$.

To obtain smoothness, for each fixed layer $j$ and basis index $i$, repeat just its word in $N$ disjoint time intervals. Lower layers of the deterministic words vanish, so their degree-$j$ parts add with no cross-terms. The leading output of layer $j$ is exclusively in the selected direction $e_{ji}$ and equals
\[
 e_{ji}\sum_{l=1}^N c_l\prod_{r=1}^j Z_{lr}
 \qquad(c_l\ne0).
\]
Here all the leaf coordinates are independent standard Gaussian after the path normalization. Other layers have degrees at most their weights. The coefficient moments and their polynomial structure in $w$ have been established after \eqref{version}. Thus the exact same family of laws $\mu_w$ meets the assumptions of Proposition~\ref{smooth}, for all choices of $j,i,N$. Its density $p_1(w,z)$ is jointly Fr\'echet smooth with the required Schwartz seminorm estimates. Since \eqref{conditionalbounds} holds for every $w$, its first inequality extends from measure domination to pointwise domination by continuity in $z$: otherwise an open ball would contradict the inequality. This proves everywhere strict positivity.

\section{The uniform upper bound and time scaling}\label{sec:convolution}
First verify the scaling and convolution of the endpoint laws. The equation is left invariant, its driving first-layer Brownian motion has stationary independent increments, and the dilations intertwine the left-invariant horizontal fields and multiply the first layer by the dilation parameter. These facts give stationary independent group increments and $g_t\stackrel{\rm law}{=}\delta_{\sqrt t}g_1$ for the finite-dimensional processes. Passing to the limit in their joint path laws on any compact time interval (the estimates proving convergence apply with the corresponding constants) preserves these distributional identities. The base horizontal Gaussians transform under exactly the same scaling, and Lebesgue measure on $C$ transforms with Jacobian $t^{Q_C/2}$. Thus the conditional density
\begin{equation}\label{scaling}
 p_t(w,z)=t^{-Q_C/2}p_1(w/\sqrt t,\delta_{1/\sqrt t}z)
\end{equation}
is a version at every positive time, and preserves the proved regularity and positivity.

We claim that $p_1(w,z)$ is bounded uniformly over the whole parameter space. Apply Corollary~\ref{cor:integrability} to \eqref{conditionalbounds} with the integer $m=2D+1$ and $r=m/(m-1)=1+1/(2D)$. This gives $\sup_w\|p_1(w,\cdot)\|_r<\infty$. By \eqref{scaling} the conditional densities of each group increment over the $m$ equal time intervals have a fixed uniform $L^r$ bound. Given all their horizontal increments $w_1,\ldots,w_m$, the group increments are conditionally independent with these laws on the corresponding horizontal cosets. The commutator subgroup $C$ is a finite-dimensional nilpotent Lie group, whose Haar measure in first-kind exponential coordinates is Lebesgue measure. This can also be seen directly: the $j$-th layer of group multiplication in either variable, with the other fixed, is the sum in that layer plus a polynomial in lower layers, giving a triangular Jacobian with determinant one.

Write each conditional group increment as $a_l c_l$, where $a_l=\exp w_l$ and $c_l$ is a random element of $C$. The transformation from its original higher-layer coordinate to $\log c_l$ is triangular with identity diagonal by BCH and hence volume preserving. After collecting the $a_l$ on the left in the group product, each $c_l$ is conjugated by a fixed product of later $a$ factors. Conjugation also acts triangularly with diagonal identity in the higher layers, because every extra bracket increases the weight; consequently it preserves the $L^r$ norm of the corresponding density. The product $a_1\cdots a_m$ differs from $\exp(\sum_l w_l)$ by a fixed element of $C$, inducing one more volume-preserving translation. Thus the conditional density of the total higher-layer coordinate is, up to volume-preserving changes, an $m$-fold convolution on the unimodular group $C$ with each $L^r$ norm uniformly bounded. Young's inequality gives a uniform $L^\infty$ bound: after $k$ factors the target reciprocal exponent is $1-k/m$, as follows by induction from $1/p_{k+1}=1/p_k+1/r-1$, and at $k=m$ it is zero. All intermediate exponents belong to $[1,\infty]$, so the ordinary Young inequality applies at every step.

When conditioning just on the total horizontal endpoint, these densities are averaged over the horizontal increments given their sum. Existence of this regular conditional law follows since the spaces are separable Banach or finite-dimensional; the uniform measure bound is unchanged by averaging. The resulting conditional law is $\mu_w$ for $\gamma$-almost every $w$. Its previously constructed density is continuous in both variables. The almost-everywhere uniform bound thus holds for all $w,z$, since a violation at one point would persist in a product of neighborhoods with positive $\gamma\times dz$ measure. This proves the claim.

To improve this bound away from the horizontal endpoint scale, take the empty loop family in \eqref{version}. The estimate \eqref{pathbound} and the tail of $R(U)$ imply that for constants $C_0,C,c>0$,
\[
 \mu_w\{\rho(z)\ge R\}\le Ce^{-cR^2}
 \quad\text{if }R\ge C_0(1+\norm w).
\]
Fix a point $z$ with $\rho(z)=R\ge C_1(1+\norm w)$ where $C_1$ is sufficiently large. Within the Euclidean unit ball about $z$ the layer achieving this maximum has norm at least $R^j-1$, so the graded radius is at least $R/2$ for large $R$. Choose $C_1\ge2C_0$ so that the tail bound applies there. Average $p_1$ over a Euclidean ball of radius $0<\epsilon\le1$ about $z$. By the gradient estimate from Proposition~\ref{smooth}, its value at the center differs from the average by at most $C(1+\norm w)^\kappa\epsilon$ for some finite $\kappa$. The ball probability is bounded by the tail above, so
\[
 p_1(w,z)\le C\epsilon^{-d}e^{-c'R^2}
             +C(1+\norm w)^\kappa\epsilon .
\]
Take $\epsilon=e^{-c'R^2/(d+1)}$. As $1+\norm w\le C R$ in this region, its fixed polynomial factor is absorbed by decreasing the positive exponential constant, yielding $p_1(w,z)\le C e^{-c''R^2}$. In the complementary region $R\le C_1(1+\norm w)$ the uniform bound suffices, since $(R-C_1\norm w)_+\le C_1$. Combining the two regions (in the first, $(R-C_1\norm w)_+\le R$) gives the upper estimate in \eqref{bounds} for $t=1$ with enlarged constants. Equation \eqref{scaling} gives the stated form at general $t$, since $\rho(\delta_{1/\sqrt t}z)=\rho(z)/\sqrt t$. The lower bound already proved at time one scales in the same fashion. This completes Theorem~\ref{density}.

\section{Equivalence of null sets}\label{sec:null}
Recall that a Borel set $E$ is Aronszajn null if, for every Carnot-spanning sequence $(X_i)$ of horizontal elements, it is a union of Borel sets $E_i$ with
$\mathcal L^1\{r\in\R:g\delta_r(X_i)\in E_i\}=0$ for every $g\in G$. Here $\mathcal L^1$ denotes one-dimensional Lebesgue measure and $\delta_r(X_i)$ is the horizontal one-parameter subgroup at parameter $r$. Theorem 6.5 of \cite{EGLL} equates this condition with Gauss--Haar nullness. A noncentered horizontal Gaussian is a translation of a centered one, and the corresponding product measure is a group translate because the higher-coordinate BCH change is triangular with unit Jacobian. Thus it suffices to use every centered nondegenerate horizontal Gaussian $\gamma$ and every $g\in G$, requiring
\[
 (\gamma\times dz)(g^{-1}E)=0.
\]
Theorem~\ref{density} gives, for each individual Gaussian $\gamma$, mutual absolute continuity of $\nu_1$ and $\gamma\times dz$, as its density is finite and everywhere positive. Hence the previous universal assertion is equivalent, with the same Gaussian and group-translation quantifiers, to $\nu_1(g^{-1}E)=0$ for every heat kernel induced by a horizontal Gaussian and every $g\in G$. This is precisely heat kernel nullness in Definition 7.1 of \cite{EGLL}. This proves the conjectured equivalence.

Finally the Gaussian Cameron--Martin theorem and the group volume-preserving coordinate transformations show that $\gamma\times dz$ and each of its left or right translates by $H\oplus C$ are equivalent. For the horizontal part this is Lemma 6.8 of \cite{EGLL}; explicitly BCH changes the horizontal coordinate by translation by the given Cameron--Martin vector and changes the higher coordinates for every fixed horizontal coordinate by a triangular map with identity diagonal. The same argument for a pure $C$ translation leaves the horizontal coordinate fixed and preserves higher-layer Lebesgue measure. Every element in $H\oplus C$ can be factored into these two types of elements, since its horizontal component is in $H$ and the remaining factor lies in the commutator subgroup. These equivalences transfer to the heat kernel by the mutual absolute continuity just proved. This gives both left and right quasi-invariance and completes Theorem~\ref{null}.

\section*{Declaration of AI assistance}
OpenAI's ChatGPT and OpenAI Codex were used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.

\end{document}